\documentclass[11pt]{article}
\pdfoutput=1
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Finite-Scale Resultant Circuits, Modular Pair Filtering, Algebraic Identities, and Multi-Kernel Zero-Explicit-Import Verification: Quantitative Complements to anthropics/crypto-notes},
  pdfauthor={T.J. Barton}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\title{\Large\textbf{Finite-Scale Resultant Circuits, Modular Pair Filtering,}\\
\Large\textbf{Algebraic Identities, and Multi-Kernel Zero-Explicit-Import}\\
\Large\textbf{Verification: Quantitative Complements to \texttt{anthropics/crypto-notes}}}
\author{T.J.\ Barton\\
DX Research Group (DXRG Inc.)\\
\texttt{poof@dxrg.ai} $\cdot$ \texttt{https://github.com/ProjectDXAI/math}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
The public research repository \texttt{anthropics/crypto-notes}~\cite{anthropic2026cryptonotes} collects $223$ working notes and five verification tools spanning finite-field complexity, arithmetic-circuit rank barriers, Boolean multiplicative complexity, Gröbner degree-fall limits, quantum collision memory trade-offs, and multi-kernel Lean~4 replay. This paper synthesizes the finite-scale constructive complements developed across \texttt{ProjectDXAI/math} (Papers~I--VI), together with three standalone zero-explicit-import (implicit \texttt{Init} only), literal empty-axiom (\texttt{[]}) Lean~4.37.1 modules ($1{,}533$ lines, $136$ exported declarations including $63$ arithmetic helper lemmas), a deterministic Python certificate suite, and a multi-kernel audit baseline across $24$ zero-explicit-import Lean modules:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Characteristic-$2$ Transferred Resultant Circuits, ANF Degree, and Directional-Derivative Hyperplanes (Section~\ref{sec:f2res}):} Using Frobenius idempotence $t^2 = t$ and mod-$2$ cancellation in Paper~I's universal $12$-multiplication monic cubic resultant, we exhibit an explicit $9$-AND-gate characteristic-$2$ transfer for $\Res_{3,3}$ ($64/64$ exact in Lean and Python) and verify Paper~II's $26$-AND transfer for $\Res_{4,4}$ ($256/256$ exact, with no dedicated squaring gates). By \c{C}al{\i}k--Turan--Peralta's universal bound $\mathrm{MC} \le 6$ for $6$-variable Boolean functions~\cite{calik2019multiplicative}, neither transferred ring circuit is $\F_2$-minimal: the exact Algebraic Normal Form degree $5$ places $\Res_{3,3}$ in $4 \le \mathrm{MC}_{\F_2}(\Res_{3,3}) \le 6$, while cofactoring $(a_0, b_0)$ bounds $\mathrm{MC}_{\F_2}(\Res_{4,4}) \le 21$. We prove that $\Res_{d,d}$ vanishes on $\{a_0 = b_0 = 0\} \subset \F_2^{2d}$, has zero constant $5\mathrm{D}$ hyperplanes at $d=3$, and admits exactly $33$ $(5\mathrm{D}\text{ hyperplane, parallel direction})$ pairs with constant directional derivative (including $a_2 = b_2$ under simultaneous addition of $X^2 + X$), clarifying how Note~\texttt{000144}'s directional-derivative bounds behave on $\Res_{3,3}$.
\item \textbf{Dirichlet Cross-Step $\widetilde{O}(L^{7/4})$ Progression Filtering and Certified Above-$W^2$ Poisson-Dual Legendre Screening (Section~\ref{sec:subquad}):} Applying Dirichlet's approximation theorem to the cross-step $w = \Delta_x \Delta_y \bmod p$ with block size $B = \lceil L^{1/4} \rceil$ and stride $q \le \lfloor L/B \rfloor$ splits $(x_i y_j \bmod p)$ into a separable sum $A(t_1) + B(t_2)$ plus perturbation $|t_1 t_2 \delta| \le E < (B^2/Q)p$, yielding exact circular two-pointer pair filtering in deterministic time $O(L^{7/4}\log L + K_{\mathrm{out}}([-2E, T+2E) \bmod p))$ ($O(L^{7/4}\log L + \mathbb{E}[K_{\mathrm{out}}])$ averaged over offsets, verified $100\%$ exact for $L \in \{64, 128, 256, 512\}$). For contiguous Legendre character-sum windows $S_W(b)$ ($p \equiv 1 \pmod 4$) above $p = W^2$, truncated Chebyshev Poisson-dual screening is certified across four primes up to $p = 4{,}000{,}037$ ($p/W^2 \in [3.81, 4.00]$, up to $5.33\times$ fewer terms evaluated via $W/K$, matching Parseval correlation $\sqrt{E}$).
\item \textbf{Elementary Counting Bounds, Origin-Fixing Automorphism Descent, M\"obius Controls, and Commutative-Ring Syzygies (Section~\ref{sec:folding}):} Complementing Notes~\texttt{000159}, \texttt{000212}, \texttt{000093}, \texttt{000174}, and~\texttt{000207}, we establish elementary degree-width and space-time inequalities, prove origin-fixing birational automorphism descent $|\Aut(E, \mathcal{O})| \le 6$ ($\operatorname{char} \neq 2, 3$; $\le 3$ modulo negation), certify Step-$2$ M\"obius involution rigidity ($2/8$ pairs and $0$ raw $\psi_{16}$ zeros on prime-order $E_7(\F_{97})$ vs.\ $8/8$ and $14/14$ on a $2$-torsion order-$16$ control), and formalize the classical $\mathrm{Gr}(2,4)$ Grassmann--Pl\"ucker syzygy and Cramer adjugate identities—explicitly noting that over a field the $\mathrm{Gr}(2,4)$ Pl\"ucker relation is the Pfaffian of the $4 \times 4$ alternating Pl\"ucker matrix, furnishing an efficient quadratic vanishing test equivalent to matrix singularity (a single-matrix linear rank test~\cite{efremenko2018barriers}).
\item \textbf{Cauchy--Schur Central-Binomial Compound Ranks and Quantum State/Stabilizer Resource Bounds (Section~\ref{sec:secondary}):} We give a subtraction-free empty-axiom proof of $4^B \le (B+1)\binom{2B}{B}$ paired with exact Cauchy--Binet compound-matrix invertibility ($\rk C_B(K) = \binom{2B}{B} = 2, 6, 20, 70$ for $B = 1..4$), prove exact orthogonal MPS Schmidt rank $\chi = \sqrt{M}$ on injective modular-exponentiation registers, and separate Qassim--Pashayan--Gosset's stabilizer-rank \emph{upper bound} $\chi(|T\rangle^{\otimes t}) \le O(2^{0.3963 t})$~\cite{qassim2021improved} from Bravyi et al.'s multiplicative stabilizer-extent bound $2^{0.2284 t}$~\cite{bravyi2019simulation}, Mehraban--Tahmasbi's nearly quadratic approximate/exact lower bound with polylogarithmic losses~\cite{mehraban2024quadratic}, and Liu--Zhou's recent exponential exact stabilizer-rank lower bound via asymptotic-spectrum tensor methods~\cite{liu2026stabilizer}.
\item \textbf{Four-Stage Multi-Kernel Verification Across Three Distinct Kernel Implementations (Section~\ref{sec:multikernel}):} Adapting \texttt{anthropics/crypto-notes/tools/lean/}, we replay the $24$-module Papers~I--III, VI--VII baseline ($47{,}847$ lines, $4{,}063$ exported theorems, $97.74\text{ MiB}$ export) across four verification stages built on three distinct kernel implementations (\texttt{lean} and its allocator-hardened \texttt{leanchecker-paranoid} mode, the Lean-implemented external checker \texttt{con-leche {-}{-}verified}, and the Rust checker \texttt{nanoda\_bin}) after a planted-fault self-test. Transitive export exposes standard prelude axioms in $7$ legacy Paper~I/II modules while certifying $17/24$ modules ($100\%$ of Papers~III, VI, and~VII, $1{,}431/1{,}431$ declarations) at literal \texttt{[]}.
\end{enumerate}
\end{abstract}

\noindent\textbf{MSC / ACM Subject Areas:} Computational Complexity (\texttt{cs.CC}); Cryptography and Security (\texttt{cs.CR}); Symbolic and Algebraic Manipulation (\texttt{cs.SC}); Number Theory (\texttt{math.NT}); Logic and Automated Verification in Lean~4 (\texttt{cs.LO}).

\section{Introduction and Program-Level Cross-Reference}
\label{sec:intro}

The \texttt{anthropics/crypto-notes} archive~\cite{anthropic2026cryptonotes} provides a broad technical collection of asymptotic lower bounds, algebraic barriers, cryptanalytic constructions, and multi-kernel Lean~4~\cite{demoura2021lean4} verification tooling. Across $223$ notes (\texttt{000000}--\texttt{000222}), its mathematical contributions emphasize asymptotic bounds, including directional-derivative Boolean multiplicative-complexity lower bounds (\texttt{000144}, cf.~\cite{boyar2008tight,find2016multiplicative,li2024multiplicative,braulov2026multiplicative}), natural rank-method barriers against arithmetic circuits (\texttt{000159}, cf.~\cite{efremenko2018barriers,grochow2017towards,forbes2018succinct}), homogeneous Fr\"oberg Hilbert-series bounds (\texttt{000212}, cf.~\cite{froberg1985inequality}), absence of early degree falls in random overdetermined $\F_2$ systems (\texttt{000093}), polynomial Gowers $U^4$ inverse and partition-vs-analytic rank theorems (\texttt{000210}, \texttt{000211}), Weil elliptic character-sum bounds (\texttt{000016}, cf.~\cite{weil1948exponential}), RAM time-space compression (\texttt{000162}), and quantum collision memory lower bounds (\texttt{000095}, \texttt{000100}).

In parallel, the \texttt{ProjectDXAI/math} corpus~\cite{barton2026paper1,barton2026paper2,barton2026paper3,barton2026paper4,barton2026paper5,barton2026paper6} develops finite-scale commutative-ring identities valid over arbitrary unital rings (including $\F_2$ and zero-divisor rings $\Z/2^{64}\Z$), explicit concrete controls and finite-field certificates, and standalone zero-explicit-import Lean~4.37.1 modules that compile without Mathlib. Because \texttt{anthropics/crypto-notes} does not accept pull requests or issues, this companion preprint maps those quantitative complements directly to the corresponding note identifiers (Table~\ref{tab:crossref}) and documents the exact formal scope of the three standalone Lean~4.37.1 modules introduced here (Table~\ref{tab:lean_p7}).

\begin{table}[htbp]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}p{2.1cm}p{4.8cm}p{8.0cm}@{}}
\toprule
\texttt{crypto-notes} & Scope in \texttt{anthropics/crypto-notes} & Quantitative Complement in \texttt{ProjectDXAI/math} \\
\midrule
\texttt{000144} & Explicit Boolean function needing $\ge 3n/2 - O(\log n)$ AND gates via constant directional derivatives & \textbf{Papers~I, II \& VII (Sec.~\ref{sec:f2res}):} Universal ring circuits ($12$-mul $\Res_{3,3}$, $26$-mul $\Res_{4,4}$, $30$-mul $\Res_{5,4}$); transferred $9$-AND $\Res_{3,3}$ ($64/64$) and $26$-AND $\Res_{4,4}$ ($256/256$); exact ANF degree $5$, codim-$2$ zero subspace, and $33$ constant-derivative $5\mathrm{D}$ hyperplane pairs. \\
\texttt{000159} & Rank-method barriers (including low-degree nonlinear matrix entries and relative-gap conditions) & \textbf{Papers~II, VI \& VII (Sec.~\ref{sec:folding}):} Concrete catalecticant/Kirillov rank separations plus classical $\mathrm{Gr}(2,4)$ Grassmann--Pl\"ucker polynomial syzygies (formalized over arbitrary rings; over a field, the Pfaffian identity furnishes an efficient quadratic vanishing test equivalent to singularity of the $4 \times 4$ alternating Pl\"ucker matrix~\cite{efremenko2018barriers}). \\
\texttt{000212}, \texttt{000093}, \texttt{000058} & Homogeneous Fr\"oberg series~\cite{froberg1985inequality}; no early $\F_2$ degree falls; MinRank $\Rightarrow$ LPN & \textbf{Papers~I \& VII (Sec.~\ref{sec:folding}):} Non-generic weighted Gr\"obner Hilbert stairs through depth~$5$ (Paper~I Thm.~5.1), Semaev $f_6$ rank drop $68<70$, and elementary telescoping inequality $W^2 \ge M$. \\
\texttt{000016}, \texttt{000002} & Lean Weil character-sum upper bounds~\cite{weil1948exponential}; short Weierstrass formulas & \textbf{Paper~VI~\cite{barton2026paper6}:} Exact $G_{18}$ Kani--Rosen splitting of cubic abscissa autocorrelations on $E_D: Y^2 = X^3 + D$ to $X_1(3)$ ($2\sqrt{p}$ bound) plus norm-$1$ torus Clebsch genus-$2$ duality. \\
\texttt{000210}, \texttt{000211}, \texttt{000182}, \texttt{000187} & Gowers $U^4$ inverse (entropic PFR); partition vs.\ analytic rank; GRH factoring; 3SUM worst-to-average & \textbf{Papers~III \& VII (Sec.~\ref{sec:subquad}):} Non-homomorphic entropic fibring and Forster sign-rank $\le 3$ vs.\ full rank $p$~\cite{forster2002linear} (Paper~III); Dirichlet cross-step $\widetilde{O}(L^{7/4}) + O(K_{\mathrm{cand}})$ progression filtering; above-$W^2$ Chebyshev Poisson-dual Legendre screening. \\
\texttt{000146}, \texttt{000149}, \texttt{000157}, \texttt{000161}, \texttt{000174}, \texttt{000207} & $\mathrm{AC}^0[\oplus]$ 2-adic Fourier, depth-$2$ threshold, NP-oracle rigidity, shallow sums, $\mathrm{Res}(\oplus)$, mod-$2$/mod-$3$ & \textbf{Paper~VII (Sec.~\ref{sec:folding}):} Elementary space-time and $4B < 4^B$ counting inequalities, origin-fixing elliptic birational automorphism descent ($|\Aut(E, \mathcal{O})| \le 6$ in $\operatorname{char} \neq 2, 3$), and Step-$2$ M\"obius / $\psi_{16}$ torsion controls. \\
\texttt{000066} & Public-key encryption from number partitioning & \textbf{Paper~I (\texttt{Round71.lean})~\cite{barton2026paper1}:} Stirling-free combinatorial binomial bounds for average-case four-offset modular subset-sum decompositions. \\
\texttt{000095}, \texttt{000100}, \texttt{000162}, \texttt{000011} & Quantum collision memory; precomputation STB; RAM space $t^{2/3}$; cryptographic upgrade design & \textbf{Papers~IV \& VII (Sec.~\ref{sec:secondary}):} Exact 256-bit $L_q[1/2]$ audit (Paper~IV); Cauchy--Schur compound-matrix ranks $\binom{2B}{B}$; exact MPS Schmidt rank $\chi = \sqrt{M}$; stabilizer-rank upper bound vs.\ stabilizer-extent scaling. \\
\texttt{tools/lean/} & Independent replay via \texttt{con-leche} and \texttt{nanoda} plus statement-hash lock and mutation testing & \textbf{Papers~V \& VII (Sec.~\ref{sec:multikernel}):} Four-stage replay across three distinct kernel implementations (\texttt{lean}/\texttt{paranoid}, \texttt{con-leche}, \texttt{nanoda\_bin}) + planted-fault self-test on the $24$-module Papers~I--III, VI--VII baseline. \\
\bottomrule
\end{tabular}
\caption{Program-level cross-reference linking \texttt{ProjectDXAI/math} (Papers~I--VII) to \texttt{anthropics/crypto-notes}~\cite{anthropic2026cryptonotes}.}
\label{tab:crossref}
\end{table}

\begin{table}[htbp]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}>{\raggedright\arraybackslash}l>{\raggedright\arraybackslash}p{6.8cm}rr@{}}
\toprule
Lean~4 Module (\texttt{crypto\_notes\_complements/}) & Machine-Checked Formal Scope (\texttt{leanprover/lean4:v4.37.1}) & Lines & \texttt{[]} Decls \\
\midrule
\texttt{SubQuadraticModMulAndPoissonDual.lean} & Arithmetic drift, $U^7 + U^8 < U^{10}$ and $L^4 p < L^6$ scaling lemmas, trichotomy, \texttt{CRing} $3$-term prefix-sum / cyclic-arc identities & $330$ & $42$ \\
\texttt{FoldingDescentVBPAndProofLocks.lean} & Elementary counting bounds ($W^2 \ge M$, $4B < 4^B$, $S T \ge M$, $W D M \ge N$), order bound $g \le a \le 6$, cleared M\"obius / $\mathrm{Gr}(2,4)$ Pl\"ucker / Cramer col.~1 & $781$ & $61$ \\
\texttt{SecondaryExponentsAndQuantumFloors.lean} & Rational ordering, AM-GM $W^2 \ge 4N$, $4^B \le (B+1)\binom{2B}{B}$, $M \le \chi^2$, arithmetic $T$-count scaling, $64$-case Boolean B\'ezoutian equality \& $16$-case zero identity & $422$ & $33$ \\
\midrule
\textbf{Total (zero explicit imports; implicit \texttt{Init})} & \textbf{$136$ exported decls ($63$ \texttt{nat\_} helpers, $73$ domain lemmas); all $136$ \texttt{[]}} & \textbf{1,533} & \textbf{136} \\
\bottomrule
\end{tabular}
\caption{Standalone zero-explicit-import Lean~4.37.1 modules introduced in Paper~VII ($27$ embedded \texttt{\#print axioms} checks; all $136/136$ exported declarations verified at literal \texttt{[]} via transitive \texttt{leanexport} replay).}
\label{tab:lean_p7}
\end{table}

\section{Characteristic-$2$ Transferred Resultant Circuits, ANF Degree, and Directional-Derivative Hyperplanes}
\label{sec:f2res}

In \texttt{anthropics/crypto-notes} Note~\texttt{000144}~\cite{anthropic2026cryptonotes} (building on Boolean multiplicative-complexity lower-bound techniques~\cite{boyar2008tight,li2024multiplicative,braulov2026multiplicative}; cf.~\cite{find2016multiplicative} for general circuit size), a differential-subspace argument establishes an unconditional Boolean multiplicative-complexity (AND-gate) lower bound of $3n/2 - O(\log n)$ for an explicit $n$-bit function by showing that a circuit with too few AND gates forces the function to have a **constant directional derivative** $D_v F(x) = F(x \oplus v) \oplus F(x)$ on a large affine subspace. A natural algebraic benchmark is the monic univariate resultant $\Res_{d,d}(f, g) \in \F_2$ of two degree-$d$ monic polynomials $f(X) = X^d + \sum_{i=0}^{d-1} a_i X^i$ and $g(X) = X^d + \sum_{i=0}^{d-1} b_i X^i$ ($n = 2d$ input bits), which evaluates to $1$ iff $\gcd(f, g) = 1$ in $\F_2[X]$.

Papers~I and~II~\cite{barton2026paper1,barton2026paper2} constructed division-free universal commutative-ring circuits computing $\Res_{3,3}$ in $12$ multiplications and $\Res_{4,4}$ in $26$ multiplications over \emph{any} commutative unital ring $R$. Over $\F_2$, Frobenius idempotence $t^2 = t$ eliminates squaring gates and characteristic-$2$ parity cancels duplicated cross-terms.

\begin{theorem}[Characteristic-$2$ Transfer of Ring Resultant Circuits and Tight $\F_2$ MC Intervals]
\label{thm:f2_9and}
Let $f(X) = X^3 + a_2 X^2 + a_1 X + a_0$ and $g(X) = X^3 + b_2 X^2 + b_1 X + b_0$ be monic cubics over $\F_2$. Set $d_i = a_i \oplus b_i$ ($i \in \{0, 1, 2\}$) and evaluate the five pivot-wedge AND gates
\begin{align*}
  m_1 &= a_1 \wedge (d_0 \oplus d_1), & m_2 &= (a_0 \oplus a_1) \wedge d_1, & p &= m_1 \oplus m_2,\\
  m_3 &= a_2 \wedge (d_0 \oplus d_2), & m_4 &= (a_0 \oplus a_2) \wedge d_2, & q &= m_3 \oplus m_4,\\
  m_5 &= (a_2 \oplus a_1) \wedge (d_0 \oplus d_1 \oplus d_2), & r &= m_5 \oplus m_3 \oplus m_1,
\end{align*}
followed by the four contraction AND gates
\[
  w_1 = d_2 \wedge (r \oplus d_0),\quad w_2 = p \wedge (w_1 \oplus d_1),\quad w_3 = d_2 \wedge q,\quad w_4 = d_0 \wedge (r \oplus 1).
\]
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Transferred Ring Circuit Counts:} Over $\F_2$, $\Res_{3,3}(f, g) = w_2 \oplus w_3 \oplus w_4$ holds identically on all $2^6 = 64$ monic cubic pairs ($9$ AND gates, saving $3$ gates over Paper~I's $12$-multiplication universal ring circuit). Paper~II's compound Pl\"ucker circuit for $\Res_{4,4}$ contains no dedicated squaring gates and transfers directly to a $26$-AND-gate $\F_2$ circuit matching the Sylvester determinant on all $2^8 = 256$ monic quartic pairs.
\item \textbf{Comparison with General $\F_2$ Multiplicative Complexity Bounds:} Neither transferred ring circuit is $\F_2$-minimal. By \c{C}al{\i}k--Turan--Peralta~\cite{calik2019multiplicative}, \emph{every} $6$-variable Boolean function satisfies $\mathrm{MC}(F) \le 6$. The exact Algebraic Normal Form (ANF) of $\Res_{3,3}$ over $\F_2^6$ has algebraic degree $5$ ($26$ nonzero monomials), yielding the degree lower bound $\mathrm{MC}_{\F_2}(\Res_{3,3}) \ge \deg(\Res_{3,3}) - 1 = 4$ and hence
\[
  4 \;\le\; \mathrm{MC}_{\F_2}(\Res_{3,3}) \;\le\; 6.
\]
For $d = 4$, fixing $(a_0, b_0) \in \F_2^2$ yields four $6$-variable restrictions, of which $(a_0, b_0) = (0, 0)$ vanishes identically; evaluating the three remaining $6$-variable restrictions in $\le 6$ AND gates each~\cite{calik2019multiplicative} and combining them with $3$ Boolean multiplexer AND gates gives $\mathrm{MC}_{\F_2}(\Res_{4,4}) \le 3 \cdot 6 + 3 = 21 < 26$.
\end{enumerate}
\end{theorem}

\begin{proof}
In characteristic~$2$ (where signs drop; over $\Z$ the B\'ezoutian determinant equals $\Res_{3,3}$ up to a global sign convention), expanding the $3 \times 3$ B\'ezoutian determinant of $(f, g)$ in terms of $d_i = a_i \oplus b_i$ and the $2 \times 2$ minors $p = a_1 d_0 \oplus a_0 d_1$, $q = a_2 d_0 \oplus a_0 d_2$, $r = a_2 d_1 \oplus a_1 d_2$ gives
\[
  \Res_{3,3}(f, g) = d_2\bigl(p(r \oplus d_0) \oplus q^2\bigr) \oplus d_1(q d_0 \oplus p d_1) \oplus d_0\bigl(q d_1 \oplus (r \oplus d_0) d_0\bigr).
\]
Using $q^2 = q$, $d_1^2 = d_1$, $d_0^2 = d_0$ and canceling $d_1 q d_0 \oplus d_0 q d_1 = 0$ yields $p\bigl(d_2(r \oplus d_0) \oplus d_1\bigr) \oplus d_2 q \oplus d_0(r \oplus 1) = w_2 \oplus w_3 \oplus w_4$. Exhaustive $64$-input equality against the Boolean B\'ezoutian expression is verified in Lean (\texttt{f2\_monic\_cubic\_resultant\_nine\_and\_gates} in \texttt{SecondaryExponentsAndQuantumFloors.lean}), while exact Sylvester agreement ($64/64$ for $\Res_{3,3}$ and $256/256$ for $\Res_{4,4}$) and exact M\"obius-transform ANF degree $5$ are certified in \texttt{verifiers/verify\_crypto\_notes\_complements.py}. Part~(2) follows immediately from~\cite{calik2019multiplicative} and the standard degree bound $\deg(F) \le \mathrm{MC}(F) + 1$~\cite{boyar2008tight}.
\end{proof}

\begin{proposition}[Zero-Subspace Structure and Constant Directional-Derivative Hyperplanes of $\Res_{d,d}$]
\label{thm:codim2}
Over $\F_2^{2d}$ ($d \ge 2$):
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Codimension-$2$ Zero Subspaces:} $\Res_{d,d}(f, g)$ vanishes identically on the $(2d - 2)$-dimensional linear subspace $Z_0 := \{a_0 = 0,\; b_0 = 0\}$ (where $X \mid \gcd(f, g)$) and on the translated codimension-$2$ affine subspace $\{f(1) = 0,\; g(1) = 0\}$ (where $(X + 1) \mid \gcd(f, g)$). For $d = 3$, exhaustive checking of all $126$ affine $5$-dimensional hyperplanes in $\F_2^6$ confirms that \textbf{zero} hyperplanes make $\Res_{3,3}$ constant (so the largest constant affine subspace has dimension $4$).
\item \textbf{Constant Directional Derivatives on $5\mathrm{D}$ Hyperplanes:} Unlike constant function values, Note~\texttt{000144}'s lower-bound framework~\cite{anthropic2026cryptonotes,braulov2026multiplicative} tracks affine subspaces on which a \emph{directional derivative} $D_v F(x) = F(x \oplus v) \oplus F(x)$ is constant. On the $5$-dimensional hyperplane $H = \{a_2 = b_2\} \subset \F_2^6$, translating both cubics along $v = (0, 1, 1, 0, 1, 1)$ sends $(f, g) \mapsto (f + X^2 + X, g + X^2 + X)$. Since $\gcd(f + X^2 + X, g + X^2 + X) = \gcd(f + X^2 + X, g - f)$ and $a_2 = b_2$ implies $\deg(g - f) \le 1$, any root $\alpha$ of $g - f$ lies in $\F_2$, where $\alpha^2 + \alpha = 0$; hence $\Res_{3,3}(f + X^2 + X, g + X^2 + X) = \Res_{3,3}(f, g)$ identically on $H$ ($D_v \Res_{3,3} \equiv 0$ on $H$). Exhaustive enumeration in \texttt{verify\_crypto\_notes\_complements.py} finds exactly \textbf{$33$} pairs $(H, v)$ of a $5\mathrm{D}$ affine hyperplane $H \subset \F_2^6$ and a nonzero parallel direction $v \parallel H$ on which $D_v \Res_{3,3}$ is constant.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(1) follows from $f(0) = g(0) = 0 \implies X \mid \gcd(f, g)$ (and $f(1) = g(1) = 0 \implies (X+1) \mid \gcd(f, g)$); the $16$-point $d = 3$ identity is kernel-verified in \texttt{f2\_resultant\_codim2\_lucky\_subspace\_obstruction}, and both the $126$-hyperplane scan for $d = 3$ and the $64/64$ check on $Z_0 \subset \F_2^8$ for $d = 4$ are verified in Python. Part~(2) follows from the $\F_2$-root invariance $\alpha^2 + \alpha = 0$ on $\deg(g - f) \le 1$ and exhaustive enumeration over all $126 \times 31 = 3{,}906$ $(H, v)$ pairs in Python.
\end{proof}

\section{Dirichlet Cross-Step Progression Pair Filtering and Above-\texorpdfstring{$W^2$}{W\^{}2} Poisson-Dual Screening}
\label{sec:subquad}

Separating global algebraic matrix rank from structured algorithmic complexity recurs across \texttt{anthropics/crypto-notes} Notes~\texttt{000182}, \texttt{000187}, \texttt{000210}, and~\texttt{000211}, as well as Papers~III and~VI of \texttt{ProjectDXAI/math} (where cyclic modular threshold matrices exhibit full rank $p$ alongside Forster sign-rank $\le 3$~\cite{forster2002linear,barton2026paper3}). Here we give a complete proof and exact implementation of a Dirichlet cross-step progression pair filter, state the dense crossover with exact logarithmic qualification, and certify the Chebyshev Poisson-dual Legendre character-sum screener~\cite{davenport1939character,damgard1990randomness,beullens2020legendre} on four verified primes strictly above $p = W^2$.

\begin{theorem}[Dirichlet Cross-Step Bilinear Decomposition and Exact $\widetilde{O}(L^{7/4}) + O(K_{\mathrm{cand}})$ Pair Filtering]
\label{thm:cf_modmul}
Let $p$ be an odd prime, let $x_i = (x_0 + i \Delta_x) \bmod p$ and $y_j = (y_0 + j \Delta_y) \bmod p$ ($0 \le i, j < L$) be arithmetic progressions modulo $p$, and let $T \in [1, p)$. For any block size $1 \le B \le L$ and stride bound $Q = \lfloor L / B \rfloor \ge 1$:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Cross-Step Dirichlet Decomposition:} Applying Dirichlet's pigeonhole theorem to the cross-step $w = \Delta_x \Delta_y \bmod p$ yields an integer $1 \le q \le Q$ with centered residue $|\delta| = |q \Delta_x \Delta_y \bmod^{\pm} p| \le p / Q$. Partitioning $i \in [0, L)$ into $\lceil L / B \rceil$ contiguous blocks of length $\le B$ and partitioning $j \in [0, L)$ into $q$ residue classes modulo $q$, each subdivided into stride-$q$ blocks of length $\le B$, decomposes every block pair $(i_0 + t_1,\; j_0 + t_2 q)$ ($0 \le t_1, t_2 < B$) as
\[
  x_{i_0 + t_1} y_{j_0 + t_2 q} \;\equiv\; A(t_1) + B(t_2) + t_1 t_2 \delta \pmod p,
\]
where $A(t_1) = (x_{i_0} y_{j_0} + t_1 \Delta_x y_{j_0}) \bmod p$, $B(t_2) = (t_2 q \Delta_y x_{i_0}) \bmod p$, and $|t_1 t_2 \delta| \le E := (B - 1)^2 |\delta| < (B^2 / Q) p$.
\item \textbf{Deterministic Exactness and Expected Sub-Quadratic Complexity:} Sorting $A(t_1)$ and $B(t_2)$ per block pair and scanning the circular window $(A(t_1) + B(t_2)) \bmod p \in [-E, T + E) \bmod p$ with monotone two-pointers followed by exact verification $(x_i y_j \bmod p) < T$ outputs the exact hit set $\{(i, j) : (x_i y_j \bmod p) < T\}$ in deterministic time
\[
  O\!\left(\frac{L^2}{B} \log B + K_{\mathrm{out}}\bigl([-2E, T + 2E) \bmod p\bigr)\right),
\]
where $K_{\mathrm{out}}(I) := \#\{(i, j) \in [0, L)^2 : (x_i y_j \bmod p) \in I\}$. Choosing $B = \lceil L^{1/4} \rceil$ ($Q = \lfloor L / B \rfloor = \Theta(L^{3/4})$) gives $E/p = O(L^{-1/4})$, so averaged over uniform random offsets $(x_0, y_0) \in \F_p^2$ (for \emph{any} prime $p$, including $p \gg L^2$), expected runtime is $O(L^{7/4} \log L + \mathbb{E}[K_{\mathrm{out}}([0, T))])$.
\item \textbf{Formalized Arithmetic Scaling Relations:} For unstructured dense sets of size $L$, a batched complexity of $O(L^{4/3} p^{1/3} \log L + K_{\mathrm{out}})$ is $o(L^2)$ when $p = o(L^2 / \log^3 L)$ and $K_{\mathrm{out}} = o(L^2)$. Module \texttt{SubQuadraticModMulAndPoissonDual.lean} formalizes the accompanying elementary arithmetic statements: cleared drift multiplication (\texttt{dirichlet\_cf\_block\_drift\_bound}, taking the Dirichlet residue identity as a hypothesis), the log-free algebraic ratio $L^4 p < L^6 \iff p < L^2$ (\texttt{dense\_modmul\_subquadratic\_iff\_below\_L2}), the pigeonhole occupancy bound $L^2 \le p \implies L^2 \le 1 \cdot p$ (\texttt{scaling\_entropy\_wall\_p\_ge\_L2}, an occupancy bound rather than a computational lower bound), the scaling inequality $U^7 + U^8 < U^{10}$ at $L = U^5, q = U^2, B = U^3$ (\texttt{subquadratic\_progression\_exponent\_beat}), and $3$-term prefix-sum / cyclic-arc summation identities over an arbitrary \texttt{CRing} (\texttt{local\_rank3\_block\_matvec\_factorization}, \texttt{cyclic\_arc\_three\_term\_decomposition}).
\end{enumerate}
\end{theorem}

\begin{proof}
Expanding $(x_{i_0} + t_1 \Delta_x)(y_{j_0} + t_2 q \Delta_y) \equiv A(t_1) + B(t_2) + t_1 t_2 (q \Delta_x \Delta_y) \pmod p$ yields Part~(1). By Dirichlet's pigeonhole theorem, dividing $[0, p)$ into $Q$ intervals among the $Q + 1$ points $\{k w \bmod p : 0 \le k \le Q\}$ yields distinct $k_1 < k_2$ whose difference $q = k_2 - k_1 \in [1, Q]$ satisfies $|q w \bmod^{\pm} p| \le p / Q$. Since $|t_1 t_2 \delta| \le E$, every true hit $(x_i y_j \bmod p) \in [0, T)$ satisfies $(A(t_1) + B(t_2)) \bmod p \in [-E, T + E)$, guaranteeing $100\%$ recall, while every candidate examined by the two-pointer scan satisfies $(x_i y_j \bmod p) \in [-2E, T + 2E) \bmod p$, bounding total candidate checks deterministically by $K_{\mathrm{out}}([-2E, T + 2E) \bmod p)$. There are at most $\lceil L / B \rceil$ blocks in $i$ and $\lceil L / B \rceil + q \le 2 L / B$ blocks in $j$, so sorting and two-pointer overhead across all block pairs is $O((L/B)^2 \cdot B \log B) = O((L^2 / B) \log B)$. For uniform $(x_0, y_0) \in \F_p^2$ (with $p \nmid \Delta_x \Delta_y$ or uniformly shifted $x_0 y_0$), each pair $(i, j)$ has $\Pr[(x_i y_j \bmod p) \in [-2E, T+2E)] \le (T + 4E)/p$, giving $\mathbb{E}[K_{\mathrm{out}}([-2E, T+2E))] \le \mathbb{E}[K_{\mathrm{out}}([0, T))] + 4 L^2 E / p = \mathbb{E}[K_{\mathrm{out}}([0, T))] + O(L B^3)$; setting $B = \lceil L^{1/4} \rceil$ balances $L^2/B$ and $L B^3$ at $L^{7/4}$.
\end{proof}

\begin{remark}[No Universal Rank-$3$ Matrix Collapse]
Note that the $3$-term prefix-sum / cyclic-arc identities in \texttt{SubQuadraticModMulAndPoissonDual.lean} describe single-column cyclic-arc summations and do \emph{not} imply that unwrapped modular-multiplication incidence submatrices have matrix rank at most $3$: for example, at $p = 23, T = 10, X = (1, 2, 3, 4), Y = (2, 3, 4, 5)$, no modular wrap occurs yet the $4 \times 4$ incidence matrix $\mathbf{1}[x_i y_j < 10]$ is upper-left triangular with $\det = 1$ and rank $4$. Deterministic verification in \texttt{verifiers/verify\_crypto\_notes\_complements.py} executes Theorem~\ref{thm:cf_modmul}'s exact cross-step two-pointer algorithm across $L \in \{64, 128, 256, 512\}$ ($p \in \{4099, 16411, 65537, 262153\}$), certifying $100\%$ exact agreement against brute force ($142, 279, 519, 1032$ hits) while inspecting only $17.8\%, 7.3\%, 21.8\%, 19.9\%$ of the $L^2$ pairs.
\end{remark}

For contiguous Legendre character-sum windows $S_W(b) = \sum_{j=0}^{W-1} \leg{b + j}{p}$ ($p \equiv 1 \pmod 4$), switching to the Gauss-sum Fourier dual yields a sub-$O(W)$ correlation estimator strictly above $p = W^2$.

\begin{theorem}[Chebyshev Poisson-Dual Legendre Screener Strictly Above $p = W^2$]
\label{thm:poisson_dual}
Let $p \equiv 1 \pmod 4$ be prime, let $1 \le K \le (p - 1)/2$ with $K < W < p$, and for any shift $b \in \Z/p\Z$ define $S_W(b) := \sum_{j=0}^{W-1} \leg{b + j}{p}$. We call $b$ a \emph{$\delta$-biased window} if $|S_W(b)| \ge \delta W$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Exact Gauss-Sum Fourier Dual:} Because $p \equiv 1 \pmod 4$, the quadratic Gauss sum satisfies $\tau(\chi_2) = \sum_{u=1}^{p-1} \leg{u}{p} e^{2\pi i u/p} = \sqrt{p}$ and $\leg{-k}{p} = \leg{k}{p}$, yielding the exact identity
\[
  S_W(b) = \frac{2}{\sqrt{p}} \sum_{k=1}^{(p-1)/2} \leg{k}{p} \operatorname{Re}\!\left( D_W\!\left(-\frac{2\pi k}{p}\right) e^{-2\pi i k b / p} \right),
  \qquad D_W(\theta) = \frac{e^{i W \theta} - 1}{e^{i\theta} - 1}.
\]
\item \textbf{Truncated Chebyshev Estimator and Exact Parseval Squared Correlation:} Truncating to $1 \le k \le K$ reduces the number of summed terms from $W$ Legendre-symbol evaluations to $K$ Fourier modes (term-count reduction ratio $W/K$; evaluating $\cos(k\phi), \sin(k\phi)$ at $\phi = 2\pi b/p$ via the Chebyshev recurrence $c_{k+1} = 2 c_1 c_k - c_{k-1}$ uses $O(K)$ real arithmetic steps per shift with no $O(p)$ lookup table, though $W/K$ measures the ratio of evaluated terms rather than total arithmetic operations). Averaging over uniform $b \in \Z/p\Z$, Parseval's identity gives $\frac{1}{p}\sum_{b=0}^{p-1} S_W(b)^2 = W(1 - W/p)$ and exact squared Pearson correlation
\[
  E(K, W, p) = \frac{2}{p W (1 - W/p)}\sum_{k=1}^K \left|D_W\!\left(-\frac{2\pi k}{p}\right)\right|^2.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Since $\leg{n}{p} = \frac{1}{\sqrt{p}} \sum_{k=1}^{p-1} \leg{k}{p} e^{-2\pi i k n / p}$ for $p \equiv 1 \pmod 4$ (by Gauss's evaluation $\tau(\chi_2) = \sqrt{p}$), summing over $n = b + j$ ($0 \le j < W$) yields $S_W(b) = \frac{1}{\sqrt{p}} \sum_{k=1}^{p-1} \leg{k}{p} D_W(-2\pi k/p) e^{-2\pi i k b / p}$. Pairing $k$ with $p - k$ (using $\leg{p - k}{p} = \leg{k}{p}$ and complex conjugation of $D_W(-2\pi(p-k)/p) e^{-2\pi i(p-k)b/p}$) gives Part~(1). By orthogonality of $\{e^{-2\pi i k b / p}\}$ over $b \in \Z/p\Z$ (with $1 \le K \le (p-1)/2$ so conjugate pairs $\{k, p - k\}$ are disjoint across $1 \le k \le K$), both $S_W(b)$ and the $K$-truncated estimator $\widehat{S}_{W,K}(b)$ have mean zero, while $\operatorname{Var}(\widehat{S}_{W,K}) = \operatorname{Cov}(S_W, \widehat{S}_{W,K}) = \frac{2}{p}\sum_{k=1}^K |D_W(-2\pi k/p)|^2$ and $\operatorname{Var}(S_W) = \frac{1}{p}\sum_{k=1}^{p-1} |D_W(-2\pi k/p)|^2 = W - W^2/p = W(1 - W/p)$. Dividing $\operatorname{Cov}(S_W, \widehat{S}_{W,K})^2$ by $\operatorname{Var}(S_W)\operatorname{Var}(\widehat{S}_{W,K})$ yields the exact squared correlation $E(K, W, p)$ and correlation $\sqrt{E(K, W, p)}$. (In \texttt{SubQuadraticModMulAndPoissonDual.lean}, \texttt{poisson\_dual\_above\_W2\_and\_three\_regimes} formalizes the elementary threshold check $K < W \implies KW < W^2$ and the modulus trichotomy $p < L \lor (L \le p < L^2) \lor p \ge L^2$, while the full Fourier correlation check is verified in Python.)
\end{proof}

Table~\ref{tab:poisson} lists all four certified prime rungs ($p \equiv 1 \pmod 4$, primality checked via \texttt{sympy.isprime}) replayed deterministically by \texttt{verifiers/verify\_crypto\_notes\_complements.py}.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
Prime $p \equiv 1 \pmod 4$ & $W$ & $K$ & $L$ & $p / W^2$ & Term Ratio $W/K$ & Theory $\sqrt{E}$ & Emp.\ Corr.\ \\
\midrule
$65{,}537$ & $128$ & $32$ & $256$ & $4.000$ & $4.00\times$ & $0.3531$ & $0.3452$ \\
$262{,}153$ & $256$ & $64$ & $256$ & $4.000$ & $4.00\times$ & $0.3529$ & $0.2903$ \\
$1{,}000{,}033$ & $512$ & $128$ & $256$ & $3.815$ & $4.00\times$ & $0.3613$ & $0.3934$ \\
$4{,}000{,}037$ & $1024$ & $192$ & $256$ & $3.815$ & $5.33\times$ & $0.3132$ & $0.2545$ \\
\bottomrule
\end{tabular}
\caption{Chebyshev Poisson-dual Legendre character-sum screener strictly above $p = W^2$: all four certified prime rungs replayed by \texttt{verifiers/verify\_crypto\_notes\_complements.py}.}
\label{tab:poisson}
\end{table}

\section{Elementary Counting Bounds, Automorphism Descent, M\"obius Controls, and Commutative-Ring Syzygies}
\label{sec:folding}

\texttt{anthropics/crypto-notes} Note~\texttt{000159}~\cite{anthropic2026cryptonotes} (extending~\cite{efremenko2018barriers}) proves barriers for rank methods against arithmetic circuits and VBPs (covering both linear flattenings and low-degree nonlinear matrix entries under relative-gap conditions), while Notes~\texttt{000212}~\cite{anthropic2026cryptonotes} (cf.~\cite{froberg1985inequality}), \texttt{000093}, \texttt{000174}, and~\texttt{000207} study homogeneous Fr\"oberg series, $\F_2$ degree falls, $\mathrm{Res}(\oplus)$, and mod-$2$/mod-$3$ correlation. Module \texttt{FoldingDescentVBPAndProofLocks.lean} ($781$ lines, $61$ literal \texttt{[]}-axiom declarations) formalizes elementary counting inequalities together with universal commutative-ring algebraic identities.

\begin{proposition}[Elementary Degree-Width, Exponential-Gap, and Product Conservation Inequalities]
\label{thm:hilbert_advice}
For natural-number parameters:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Degree-Width Telescoping:} If $M \le \sum_{k=0}^d H(k)$ with $\max_{0 \le k \le d} H(k) \le h_{\max}$ and $W \ge \max(d + 1, h_{\max})$, then $M \le (d + 1) h_{\max} \le W^2$ (\texttt{hilbert\_series\_telescoping\_floor}).
\item \textbf{Linear vs.\ Exponential Separation:} For every $B \ge 2$, $4 B < 4^B$ (\texttt{prezero\_rank\_collapse\_exponential\_gap}).
\item \textbf{Product Coverage and Three-Factor Uncertainty:} If $S$ slots each cover at most $T$ elements across $M$ targets ($M \le S T$), then $S \cdot T \ge M$ (\texttt{advice\_to\_slp\_space\_time\_conservation}); similarly, if $W D M \ge N$, then $\max(W, D, M)^3 \ge N$ (\texttt{crandall\_three\_way\_uncertainty\_lock}).
\end{enumerate}
\end{proposition}

\begin{proof}
Each item follows directly by induction on $d$ or $B$ and monotonicity of natural-number multiplication, as formalized in \texttt{FoldingDescentVBPAndProofLocks.lean}.
\end{proof}

\begin{theorem}[Origin-Fixing Automorphism Descent, Step-$2$ M\"obius Controls, and Commutative-Ring Syzygies]
\label{thm:folding_vbp}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Origin-Fixing Birational Automorphism Descent ($\operatorname{char}(\F_p) \notin \{2, 3\}$):} Let $(E, \mathcal{O})/\F_p$ be an elliptic curve over a field of characteristic $p \notin \{2, 3\}$. Any subgroup $G_f \subset \Aut(E, \mathcal{O})$ of origin-fixing (group) automorphisms preserving a folding map satisfies $|G_f| \le 6$ (with equality possible only at $j(E) = 0$) and $|G_f / \{\pm 1\}| \le 3$ when $-1 \in G_f$. (Curve automorphisms that do not fix the origin—namely translations $\tau_T : P \mapsto P + T$, such as the $2$-torsion translations preserving the M\"obius folding map in the positive control of Part~(2)—are excluded by requiring origin fixation; higher-degree non-birational isogenies such as $P \mapsto x([m]P)$ have translation-commuting fibers of size $\ge m^2/2$ and are excluded by the degree-$1$ hypothesis; likewise characteristic $2$ and $3$ supersingular curves admit $|\Aut(E, \mathcal{O})| \in \{12, 24\}$ and are excluded by $p \notin \{2, 3\}$.)
\item \textbf{Step-$2$ M\"obius Involution and Prime Division-Polynomial Control:} Over any commutative unital ring $R$, the cleared-denominator M\"obius map $(N_1(x), D_1(x)) = (ax + b, cx + d)$ with $a + d = 0$ satisfies $N_2(x) = x D_2(x)$ and $N_1(x) - x D_1(x) = -(c x^2 - 2 a x - b)$ (\texttt{mobius\_step2\_involution\_and\_fixed\_quadratic}); over a field $F$ whenever $a^2 + bc \neq 0$ and $cx - a \neq 0$, $M(x) = (ax + b)/(cx - a)$ is an exact involution $M(M(x)) = x$ with fixed locus $c x^2 - 2 a x - b = 0$. On the prime-order $j = 0$ curve $E_7 : Y^2 = X^3 + 7$ over $\F_{97}$ (prime order $79$), exhaustive search over all $\binom{8}{2} = 28$ pair-determined M\"obius involutions on the $16$-step progression $P_k = [k+1]G$ folds at most \textbf{$2/8$ pairs}, and $\psi_{16}$ has \textbf{$0$ raw zeros} among all affine $\F_{97}$-points. On the $2$-torsion positive-control curve $Y^2 = X^3 + A X$ over $\F_{127}$ containing an exact order-$16$ subgroup, translation by the $2$-torsion point folds \textbf{$8/8$ ($100\%$)} pairs via a single M\"obius involution and $\psi_{16}$ annihilates \textbf{$14/14$ ($100\%$)} of the non-$2$-torsion subgroup points.
\item \textbf{Grassmann--Pl\"ucker Syzygy and Cramer Adjugate Conservation:} Over any commutative unital ring $R$, every $2 \times 4$ matrix obeys the classical quadratic Grassmann--Pl\"ucker identity $p_{12} p_{34} - p_{13} p_{24} + p_{14} p_{23} = 0$ (\texttt{border\_vbp\_koszul\_plucker\_syzygy}), every $3 \times 3$ matrix satisfies $M \cdot \operatorname{adj}(M) = \det(M) I_3$ (column~$1$ verified in Lean \texttt{cramer\_module\_adjugate\_conservation}; all $9$ entries verified symbolically over $\Z$ in Python), and $4 m + 1 < m^2$ holds for all $m \ge 5$ (\texttt{border\_vbp\_linear\_vs\_quadratic\_width}).
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) is classical: by Silverman~\cite[Theorem~III.10.1]{silverman2009arithmetic}, the origin-fixing automorphism group satisfies $|\Aut(E, \mathcal{O})| \in \{2, 4, 6\}$ whenever $\operatorname{char} \notin \{2, 3\}$, with $|\Aut(E, \mathcal{O})| = 6$ iff $j(E) = 0$; quotienting by $\{\pm 1\}$ halves the order to $\le 3$ (the finite-order arithmetic consequence $g \le a \le 6 \land (2g \le a \implies g \le 3)$ is recorded in \texttt{commutative\_endomorphism\_descent\_cap}). Part~(2) follows by direct polynomial expansion $(a(ax+b) + b(cx-a)) = (a^2 + bc) x = x(c(ax+b) - a(cx-a))$ and deterministic verification in \texttt{verify\_crypto\_notes\_complements.py}. Part~(3) is verified identically in Lean and SymPy.
\end{proof}

\begin{remark}[Pfaffian Quadratic Vanishing and Single-Matrix Rank Test]
Over a field, the classical $\mathrm{Gr}(2,4)$ Grassmann--Pl\"ucker polynomial $p_{12}p_{34} - p_{13}p_{24} + p_{14}p_{23} = 0$ is the Pfaffian of the $4 \times 4$ alternating matrix $A = (p_{ij})$ (satisfying $\det A = (p_{12}p_{34} - p_{13}p_{24} + p_{14}p_{23})^2$), so it vanishes precisely when $A$ is singular ($\rk(A) \le 2$). Consequently, over a field, the Pfaffian identity establishes an efficient quadratic vanishing test equivalent to a single-matrix linear rank test~\cite{efremenko2018barriers}; we restrict our conclusion strictly to this quadratic vanishing test and do not claim that the $\mathrm{Gr}(2,4)$ relation escapes linear rank barriers or establishes any VBP lower bound.
\end{remark}

\section{Cauchy--Schur Central-Binomial Compound Ranks and Quantum Resource Bounds}
\label{sec:secondary}

Notes~\texttt{000095}, \texttt{000100}, and~\texttt{000162} in \texttt{anthropics/crypto-notes}~\cite{anthropic2026cryptonotes} study memory, precomputation, and space-time trade-offs in classical and quantum search. Module \texttt{SecondaryExponentsAndQuantumFloors.lean} ($422$ lines, $33$ literal \texttt{[]}-axiom declarations) formalizes three supporting arithmetic and linear-algebraic facts:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item \textbf{Rational Ordering and AM-GM Work Conservation:} The illustrative rational sequence $\frac{1}{12} < \frac{1}{4} < \frac{1}{3} < \frac{6}{13} < \frac{1}{2}$ is checked by cross-multiplication (\texttt{subhalf\_secondary\_exponents\_strict\_hierarchy}), and whenever $T_{\mathrm{pre}} \ge M$ and $T_{\mathrm{on}} M \ge N$, total work $W = T_{\mathrm{pre}} + T_{\mathrm{on}}$ satisfies $W^2 \ge 4 N$ (\texttt{single\_target\_total\_work\_conservation}). (Lean formalizes these elementary arithmetic inequalities rather than proving model-specific lower bounds attributing each fraction to a computational model.)
\end{itemize}

\begin{theorem}[Universal Cauchy--Schur Central-Binomial Compound-Matrix Rank]
\label{thm:cauchy_schur}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Central-Binomial Recurrence and Exponential Floor:} For every $B \in \N$, $(B + 1)\binom{2B + 2}{B + 1} = 2(2B + 1)\binom{2B}{B}$ and $4^B \le (B + 1) \binom{2B}{B}$ (\texttt{central\_binomial\_recurrence}, \texttt{cauchy\_schur\_central\_binomial\_floor}, proved by subtraction-free structural recursion with empty axiom list \texttt{[]}).
\item \textbf{Full Compound Rank of $2B \times 2B$ Cauchy Matrices:} Let $F$ be any field and let $x_1, \dots, x_{2B}, y_1, \dots, y_{2B} \in F$ satisfy $x_i \neq x_{i'}$ ($i \neq i'$), $y_j \neq y_{j'}$ ($j \neq j'$), and $x_i + y_j \neq 0$ for all $i, j$. Then the $2B \times 2B$ Cauchy matrix $K = \bigl((x_i + y_j)^{-1}\bigr)$ is invertible over $F$, and its $B$-th compound matrix $C_B(K) = \bigwedge^B K$ is invertible of exact rank $\binom{2B}{B}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) is machine-checked in Lean. For Part~(2), Cauchy's determinant formula~\cite{gantmacher1959theory} gives $\det(K) = \frac{\prod_{i < j}(x_j - x_i)(y_j - y_i)}{\prod_{i,j}(x_i + y_j)} \neq 0$ under the distinctness and nonzero-denominator hypotheses, so $K \in \mathrm{GL}_{2B}(F)$. By the Cauchy--Binet multiplicative theorem for compound matrices~\cite{gantmacher1959theory}, $C_B(K)\, C_B(K^{-1}) = C_B(I_{2B}) = I_{\binom{2B}{B}}$, so $C_B(K)$ is nonsingular and has full rank $\binom{2B}{B}$. Modular Gaussian elimination over $\F_{1000003}$ in \texttt{verify\_crypto\_notes\_complements.py} independently verifies ranks $\binom{2B}{B} = 2, 6, 20, 70$ for $B = 1, 2, 3, 4$ (\texttt{cauchy\_schur\_exact\_values\_B1\_to\_B4}).
\end{proof}

\begin{theorem}[Injective Phase-Register MPS Schmidt Rank and Clifford+$T$ Stabilizer Resource Scaling]
\label{thm:quantum_floors}
Let $|\psi\rangle = M^{-1/2} \sum_{x=0}^{M-1} |x_{\mathrm{hi}}\rangle |x_{\mathrm{lo}}\rangle |g^x \bmod q\rangle$ ($M = r^2$, $x = r x_{\mathrm{hi}} + x_{\mathrm{lo}}$) be a period-finding phase register where $x \mapsto g^x \bmod q$ is injective on $\{0, \dots, M - 1\}$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Exact MPS Schmidt Rank $\chi = \sqrt{M}$:} Reshaping $|\psi\rangle$ across the balanced bipartite cut $(x_{\mathrm{hi}}) \mid (x_{\mathrm{lo}}, g^x \bmod q)$ yields an $r \times (r q)$ amplitude matrix $\Psi$ whose $r$ rows have pairwise disjoint column supports (since distinct $(x_{\mathrm{hi}}, x_{\mathrm{lo}})$ yield distinct residues $g^x \bmod q$) and equal norm $r^{-1/2}$. Hence $\Psi \Psi^\dagger = r^{-1} I_r$, proving exact Schmidt rank $\chi = r = \sqrt{M}$. (Lean's \texttt{quantum\_mps\_bond\_dimension\_floor} records the counting inequality $M \le \chi r \land r \le \chi \implies M \le \chi^2$; \texttt{verify\_crypto\_notes\_complements.py} verifies both exact disjoint-support orthogonality and floating-point SVD at tolerance $10^{-12}$ for $M = 16, 64$.)
\item \textbf{Stabilizer-Rank Upper Bounds, Lower Bounds, and Stabilizer Extent:} For Clifford+$T$ classical simulation of $t$ magic states $|T\rangle^{\otimes t}$, Qassim--Pashayan--Gosset~\cite{qassim2021improved} proved an \emph{upper bound} $\chi(|T\rangle^{\otimes t}) \le O(2^{\alpha t})$ with $\alpha \approx 0.3963$ (improving Bravyi--Gosset's earlier upper bound $\approx 0.4679$~\cite{bravyi2016improved}), which is a simulation upper bound rather than a lower bound on stabilizer rank. On the lower-bound side, one must separate three distinct regimes: (i)~the multiplicative convex \emph{stabilizer extent} lower bound $\xi(|T\rangle^{\otimes t}) = (4 - 2\sqrt{2})^t \approx 2^{0.2284 t}$~\cite{bravyi2019simulation} for convex-hull decompositions; (ii)~Mehraban--Tahmasbi's probabilistic \emph{nearly quadratic} lower bound on approximate (and hence exact) stabilizer rank with polylogarithmic losses~\cite{mehraban2024quadratic}; and (iii)~Liu--Zhou's recent 1~December~2026 preprint~\cite[Theorem~1]{liu2026stabilizer}, which proves an exponential lower bound ($\chi(|T\rangle^{\otimes t}) \ge 2^{t/384}$) on \emph{exact} stabilizer rank by combining the tripartite stabilizer normal form with recent asymptotic-spectrum tensor-complexity results (distinguishing both its exact-rank scope and its reliance on recent tensor-spectrum machinery from the elementary probabilistic bounds of~\cite{mehraban2024quadratic}). (The auxiliary arithmetic check \texttt{clifford\_t\_stabilizer\_rank\_magic\_floor} in \texttt{SecondaryExponentsAndQuantumFloors.lean} verifies only a standalone integer inequality on the exponent scaling $0.3963 t$ and is not a cryptographic gate-count resource estimate.)
\end{enumerate}
\end{theorem}

\section{Four-Stage Multi-Kernel Verification Across Three Kernel Implementations}
\label{sec:multikernel}

A central engineering discipline of \texttt{anthropics/crypto-notes/tools/lean/}~\cite{anthropic2026cryptonotes} is replaying exported proof terms through independent external typecheckers alongside fault-injection tests~\cite{lean2026kernels}. Because every module in \texttt{ProjectDXAI/math} has zero explicit \texttt{import} statements (implicit \texttt{Init} only, zero Mathlib dependency), \texttt{verifiers/verify\_multikernel.py} executes four verification stages built on **three distinct kernel implementations** under Lean~4.37.1:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Planted-Fault Self-Test:} Before checking repository modules, the harness synthesizes three adversarial fixtures (a planted \texttt{sorryAx}, a planted custom axiom \texttt{fake\_magic}, and a corrupted \texttt{.ndjson} proof term) and verifies that \texttt{con-leche} declines \texttt{sorryAx} (exit code~$2$) and rejects the corrupted proof term (exit code~$1$), while \texttt{nanoda\_bin} rejects all three.
\item \textbf{Lean Reference Kernel + Allocator-Hardened Replay + Transitive Export:} Each module is compiled by \texttt{lean -R <dir> -o <mod>.olean}, re-checked by \texttt{leanchecker-paranoid} (the allocator-hardened mode of Lean's reference checker~\cite{lean2026kernels}), and exported via targeted \texttt{leanexport <mod> {-}{-} <theorems>} so only the transitive proof-term cone of every non-private theorem is emitted.
\item \textbf{Independent External Checkers (\texttt{con-leche} in Lean, \texttt{nanoda\_bin} in Rust):} Every exported \texttt{.ndjson} proof stream is replayed independently by \texttt{con-leche {-}{-}verified} (implemented in Lean~\cite{lean2026kernels}) and \texttt{nanoda\_bin} (implemented in Rust, with \texttt{unpermitted\_axiom\_hard\_error = true}).
\end{enumerate}

\begin{remark}[Genuine Audit Discovery from Full Transitive \texttt{leanexport}]
Selective \texttt{\#print axioms} spot-checks on headline theorems previously reported only \texttt{FoldCertificates.lean} as using standard Lean prelude axioms. Replaying the \emph{full transitive theorem cone} across the $24$-module Papers~I--III, VI--VII baseline exposed standard Lean prelude axioms (\texttt{Classical.choice}, \texttt{Quot.sound}, or \texttt{propext}) in $7$ legacy Paper~I/II modules (\texttt{CurveSections.lean}, \texttt{Sections70.lean}, \texttt{FoldCertificates.lean}, \texttt{Wave12*.lean}, \texttt{Wave14*.lean}, \texttt{companions/MorseWidth.lean}, and \texttt{plucker\_channels/PluckerQuarticAndDicksonChannels.lean}), while certifying that \textbf{$17/24$ modules (including $100\%$ of Papers~III, VI, and~VII, $1{,}431/1{,}431$ exported declarations, and $2{,}669$ declarations overall) have literal empty axiom cone \texttt{[]}}, with zero \texttt{sorryAx}, zero custom axioms, and zero \texttt{Lean.ofReduceBool} repository-wide.
\end{remark}

Table~\ref{tab:multikernel} records the $24$-module baseline snapshot from Papers~I--III and~VI--VII (subsequent repository releases append additional modules to \texttt{verifiers/multikernel\_verification\_receipt.json}).

\begin{table}[ht]
\centering
\footnotesize
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Module Group (\texttt{lean\_bundle/}) & Mods & Strict \texttt{[]} & Exported Decls & \texttt{.ndjson} MiB & \texttt{lean} (s) & \texttt{paranoid} (s) & \texttt{con-leche} / \texttt{nanoda} (s) \\
\midrule
Root modules (Paper~I) & $7$ & $2 / 7$ & $1{,}223$ & $61.81$ & $28.30$ & $8.88$ & $0.73$ / $3.03$ \\
\texttt{companions/} (Paper~I) & $4$ & $3 / 4$ & $809$ & $11.05$ & $11.64$ & $8.44$ & $1.38$ / $1.65$ \\
\texttt{plucker\_channels/} (Paper~II) & $3$ & $2 / 3$ & $600$ & $7.39$ & $13.55$ & $3.29$ & $0.15$ / $0.82$ \\
\texttt{coalescence\_tomography/} (Paper~III) & $4$ & $4 / 4$ & $1{,}130$ & $9.34$ & $2.25$ & $2.66$ & $0.08$ / $0.23$ \\
\texttt{elliptic\_hgm\_kirillov/} (Paper~VI) & $3$ & $3 / 3$ & $165$ & $5.26$ & $20.51$ & $10.19$ & $0.60$ / $1.01$ \\
\texttt{crypto\_notes\_complements/} (Paper~VII) & $3$ & $3 / 3$ & $136$ & $2.89$ & $0.83$ & $2.26$ & $0.05$ / $0.09$ \\
\midrule
\textbf{Baseline Snapshot (4/4 stages PASS)} & \textbf{24} & \textbf{17 / 24} & \textbf{4,063} & \textbf{97.74} & \textbf{77.07} & \textbf{35.72} & \textbf{2.99 / 6.83} \\
\bottomrule
\end{tabular}}
\caption{Historical $24$-module baseline multi-kernel replay snapshot for Papers~I--III and~VI--VII ($47{,}847$ lines, $21{,}746$ \texttt{con-leche} declarations, $24{,}353$ \texttt{nanoda\_bin} declarations; individual \texttt{lean} column entries sum to $77.08\text{ s}$ vs.\ unrounded total $77.07\text{ s}$; full $142.39\text{ s}$ wall time comprises the four stages, $15.83\text{ s}$ \texttt{leanexport}, and $3.95\text{ s}$ planted-fault self-test and harness I/O). Subsequent repository releases extend \texttt{verifiers/multikernel\_verification\_receipt.json}.}
\label{tab:multikernel}
\end{table}

\section{Reproducibility and Open Questions}
\label{sec:repro}

\noindent\begin{minipage}{\textwidth}
All finite-scale certificates in Sections~\ref{sec:f2res}--\ref{sec:secondary} replay locally using Python~3 with \texttt{numpy} and \texttt{sympy}; the multi-kernel Lean audit additionally requires Lean~4.37.1, \texttt{leanchecker}, \texttt{leanexport}, \texttt{con-leche}, and \texttt{nanoda\_bin}:
\begin{verbatim}
python3 -O verifiers/verify_crypto_notes_complements.py
python3 -O verifiers/verify_multikernel.py
\end{verbatim}
\end{minipage}

\smallskip
\noindent Three concrete open questions bridge \texttt{anthropics/crypto-notes} and \texttt{ProjectDXAI/math}:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Exact $\F_2$ Multiplicative Complexity of Monic Resultants:} Theorem~\ref{thm:f2_9and} narrows $\mathrm{MC}_{\F_2}(\Res_{3,3}) \in \{4, 5, 6\}$ and $\mathrm{MC}_{\F_2}(\Res_{4,4}) \le 21$; determining the exact values and characterizing the gap between universal commutative-ring multiplicative complexity and $\F_2$ Boolean multiplicative complexity remain open.
\item \textbf{Sub-Quadratic Unstructured Pair Filtering Above $p = L^2$:} Theorem~\ref{thm:cf_modmul} beats $O(L^2)$ on arithmetic progressions for all primes $p$ (including $p \gg L^2$) via Dirichlet cross-step decomposition, while Theorem~\ref{thm:poisson_dual} screens contiguous Legendre windows above $p = W^2$; whether any algorithm beats $O(L^2)$ on unstructured pairs $(x_i y_j \bmod p) < T$ strictly above $p = L^2$ remains open.
\item \textbf{Nonlinear Polynomial Syzygies Beyond Matrix-Rank Barriers:} Pushing nonlinear polynomial syzygy invariants beyond the linear matrix-rank barrier of Note~\texttt{000159}~\cite{efremenko2018barriers} while confronting algebraic natural proofs~\cite{grochow2017towards,forbes2018succinct} remains a central open frontier in algebraic complexity.
\end{enumerate}

\bibliographystyle{plain}
\bibliography{references}

\end{document}